\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\pdftrailerid{}
\hypersetup{pdfauthor={Peter Graham},
  pdftitle={Automatic numbers that group cellular automata cannot generate}}
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
\DeclareUnicodeCharacter{2209}{\ensuremath{\notin}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2286}{\ensuremath{\subseteq}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{connectingstep}{Connecting step}
\newcommand{\GCA}{\mathrm{GCA}}
\newcommand{\PC}{\mathcal P}
\title{Automatic numbers that group cellular automata cannot generate}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 31, 2026}

\begin{document}
\maketitle

\begin{abstract}
For every integer $k\ge2$ that is not a prime power and every base $b\ge2$, we give a real number whose base-$b$ digits form a $k$-automatic sequence, yet the number is not generated by any group cellular automaton started from a finite configuration. This answers a question of Castronuovo, Dennunzio and Margara. They showed that such automata generate exactly the numbers whose $n$-th digit is a function of the $n$-th terms of finitely many automatic sequences in distinct prime bases, and hence all numbers whose digits are automatic in a prime power base. The digits of our number record, for $n=0,1,2,\dots$, whether the last nonzero base-$k$ digit of $n$ is $1$. Given automatic sequences in distinct prime bases, the finiteness of these sequences' kernels and the Chinese remainder theorem yield two integers at which each sequence takes equal values, although only one of the integers has last nonzero digit $1$. We prove in Lean that the number has no base-$b$ expansion of this form, and deduce the result for cellular automata from the characterization of Castronuovo, Dennunzio and Margara.

This work has not yet been reviewed by experts. The proofs, Lean formalization, computations, code and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}

A group cellular automaton on a finite group $G$ is a cellular automaton $F\colon G^{\mathbb Z}\to G^{\mathbb Z}$ that is also a group endomorphism. Fix a base $b\ge2$. Castronuovo, Dennunzio and Margara \cite{cdm} study the set $\GCA_b$ of real numbers
\[
\sum_{t\ge0}\tau\bigl(F^t(c)_i\bigr)\,b^{-t-1},
\]
where $F$ is a group cellular automaton on some finite group $G$, all but finitely many cells of $c\in G^{\mathbb Z}$ hold the identity, $i\in\mathbb Z$ is a cell and $\tau$ maps $G$ to $\{0,\dots,b-1\}$. For $k\ge2$, a sequence $u$ over a finite alphabet is \emph{$k$-automatic} if its $k$-kernel, the set of all sequences $m\mapsto u(k^em+s)$ with $e\ge0$ and $0\le s<k^e$, is finite. Equivalently, a finite automaton computes $u(n)$ from the base-$k$ digits of $n$ \cite[Theorem~6.6.2]{as}.

We call a number in $[0,1]$ \emph{$k$-automatic in base $b$} if it equals $\sum_{n\ge0}d(n)b^{-n-1}$ for some $k$-automatic sequence of digits $d(n)\in\{0,\dots,b-1\}$, and \emph{automatic in base $b$} if this holds for some $k\ge2$. Here $k$ need not equal $b$. Castronuovo, Dennunzio and Margara compare $\GCA_b$ with the automatic numbers in base $b$.

Let $\PC_b$ be the set of numbers $\sum_{n\ge0}a(n)b^{-n-1}$ with $a(n)\in\{0,\dots,b-1\}$ of the form
\begin{equation}\label{eq:coding}
a(n)=\varphi\bigl(u_1(n),\dots,u_t(n)\bigr)\qquad(n\ge0),
\end{equation}
where $t\ge1$, $\ell_1,\dots,\ell_t$ are distinct primes, each $u_i$ is an $\ell_i$-automatic sequence over a finite alphabet $\Delta_i$, and $\varphi\colon\Delta_1\times\dots\times\Delta_t\to\{0,\dots,b-1\}$ is any map. We call $a$ a \emph{coding} of the tuple $(u_1,\dots,u_t)$. All numbers in $\PC_b$ and $\GCA_b$ lie in $[0,1]$.

Castronuovo, Dennunzio and Margara prove that $\GCA_b=\PC_b$ (Theorem~\ref{thm:cdm} below). If $k$ is a power of a prime $\ell$, then $k$-automatic sequences are $\ell$-automatic, so $\GCA_b$ contains every number that is $k$-automatic in base $b$. Problem 9.12 of \cite{cdm} asks, ``Does $\GCA_b$ contain every automatic number?'' and explains that the question is which $k$-automatic sequences, with $k$ not a prime power, have the form \eqref{eq:coding}. We show that for each such $k$ some do not. For $n\ge1$ let $f_k(n)=1$ if the last (least significant) nonzero base-$k$ digit of $n$ is $1$, and let $f_k(n)=0$ otherwise. Put $f_k(0)=0$. For example, $f_6$ begins $0,1,0,0,0,0,1,1,0,0,0,0,0,1$.

\begin{theorem}\label{thm:main}
Let $k,b\ge2$ be integers.
\begin{enumerate}
\item[(i)] The sequence $f_k$ is $k$-automatic.
\item[(ii)] If $k$ is not a prime power, then $\sum_{n\ge0}f_k(n)b^{-n-1}\notin\PC_b$.
\item[(iii)] The set $\PC_b$ contains every number in $[0,1]$ that is $k$-automatic in base $b$ if and only if $k$ is a prime power.
\end{enumerate}
\end{theorem}

\begin{theorem}[Castronuovo, Dennunzio and Margara {\cite[Proposition~8.1(1)]{cdm}}]\label{thm:cdm}
For every $b\ge2$, $\GCA_b=\PC_b$.
\end{theorem}

The step from Theorem~\ref{thm:main} to cellular automata applies Theorem~\ref{thm:cdm} and is not part of our Lean proof.

\begin{connectingstep}\label{step:gca}
By Theorem~\ref{thm:cdm}, proved in \cite[Proposition~8.1(1)]{cdm}, Theorem~\ref{thm:main} holds with $\GCA_b$ in place of $\PC_b$. In particular, for every $b\ge2$ the set $\GCA_b$ does not contain every automatic number in base $b$, so the answer to the question in Problem 9.12 is no.
\end{connectingstep}

By contrast, general cellular automata generate every automatic number in every base \cite[Theorem~7.10]{cdm}. Theorem~\ref{thm:main} does not decide which $k$-automatic sequences have the form \eqref{eq:coding}, the rest of Problem 9.12.

The difficulty is that the primes $\ell_i$ and the sequences $u_i$ are arbitrary. For example, every sequence with period $2^e$ is $2$-automatic, since the elements $m\mapsto u(2^{e'}m+s)$ of its $2$-kernel with $e'\ge e$ are constant. The same holds for every prime. So the $u_i$ can depend on $n$ modulo any fixed powers of $2$, of $3$ and of further primes, and any two integers are told apart by some choice of them. The integers that we compare must therefore depend on the $u_i$. We write $k=p^ar$ with $r$ prime to $p$ and look at integers that agree modulo high powers of all the primes other than $p$. Among enough of them, two are indistinguishable for every $u_i$, and they stay so when a common multiple of a large power of $p$ is added (Lemma~\ref{lem:suffix}). Their residues modulo powers of $p$ can be prescribed in advance, and we choose these so that one of the two shifted integers has last nonzero digit $1$ and the other does not.

\section{Integers that prime bases cannot tell apart}

\begin{lemma}\label{lem:suffix}
Let $\ell_1,\dots,\ell_t$ be primes, not necessarily distinct, and let $u_s$ be an $\ell_s$-automatic sequence over a finite alphabet for each $1\le s\le t$. Let $p$ be a prime, $a\ge0$, and $q\ge1$ an integer prime to $p$. There is an integer $M\ge2$ such that for all $L\ge0$ and all $x_0,\dots,x_{M-1}\in\{0,\dots,p^{aL}-1\}$ there are $0\le i<j<M$ and integers $m,n\ge0$ with
\[
m\equiv x_i,\quad n\equiv x_j\pmod{p^{aL}},\qquad m\equiv n\equiv0\pmod{q^L},
\]
and $u_s(m+h)=u_s(n+h)$ for all $1\le s\le t$ and all $0\le h<(p^aq)^L$ divisible by $p^{aL}$.
\end{lemma}

\begin{proof}
Let $u_s$ take values in $\Delta_s$ and have $K_s$ sequences in its $\ell_s$-kernel, and put $M=1+\prod_sK_s|\Delta_s|^{K_s}$. Given $L$ and the $x_\mu$, write $P=p^{aL}$ and $Q=(p^aq)^L$, and choose $D\ge1$ with $2^D>2Q$, so that $\ell^D>2Q$ for every prime $\ell$. Then $P\le Q<p^D$, so $P$ divides $p^D$. For each $\mu<M$ the Chinese remainder theorem gives $n_\mu\ge0$ with $n_\mu\equiv x_\mu\pmod{p^D}$ that is divisible by $q^L$ and by $\ell_s^D$ whenever $\ell_s\ne p$.

Attach to $\mu$, for each $s$, the values at $\lfloor n_\mu/\ell_s^D\rfloor$ of all sequences in the $\ell_s$-kernel of $u_s$ and, if $\ell_s=p$, also the kernel element $g_\mu(y)=u_s(Py+x_\mu)$. There are fewer than $M$ possibilities, so two indices $0\le i<j<M$ have the same data. Let $m=n_i$ and $n=n_j$. Let $0\le h<Q$ be divisible by $P$, and write $h=PH$.

If $\ell_s\ne p$, then $h<\ell_s^D$, so $y\mapsto u_s(\ell_s^Dy+h)$ is in the kernel. Its values at $m/\ell_s^D$ and $n/\ell_s^D$ agree, that is, $u_s(m+h)=u_s(n+h)$.

If $\ell_s=p$, write $m=p^DN+x_i$ and $n=p^DN'+x_j$. Since $x_i+h<2Q<p^D$, the sequence $v(y)=u_s(p^Dy+x_i+h)$ is in the kernel, so $v(N)=v(N')$. Moreover $v(y)=g_i\bigl((p^D/P)y+H\bigr)$, and $g_i=g_j$ gives $v(y)=u_s(p^Dy+x_j+h)$. Hence $u_s(m+h)=v(N)=v(N')=u_s(n+h)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

(i) Let $0\le s<k^e$. If $s=0$, then $f_k(k^em+s)=f_k(m)$. If $s>0$, the last nonzero digit of $k^em+s$ is that of $s$, so $f_k(k^em+s)=f_k(s)$. The $k$-kernel of $f_k$ therefore consists of $f_k$ and constant sequences with values in $\{0,1\}$.

(ii) Suppose that the number lies in $\PC_b$, with digits $a(n)$ as in \eqref{eq:coding}. Since $k$ is not a prime power, $k\ge6$, and $f_k(kn+1)=1$ and $f_k(kn+2)=0$ for all $n$. So $f_k$ is neither eventually $0$ nor eventually $b-1$. A number with such an expansion has no other one in base $b$, and therefore $f_k(n)=a(n)=\varphi(u_1(n),\dots,u_t(n))$ for all $n$.

Write $k=p^ar$ with $p$ prime, $a\ge1$, $r\ge2$ and $r$ prime to $p$. Take $M$ from Lemma~\ref{lem:suffix} with $q=r$, put $L=M$, and let
\[
x_\mu=p^{a\mu}\,(r^\mu\bmod p^a)<p^{a(\mu+1)}\le p^{aL}\qquad(0\le\mu<M).
\]
The lemma gives $0\le i<j<M$ and $m,n$. Choose $0\le h<k^L$ with $h\equiv0\pmod{p^{aL}}$ and $h\equiv k^i\pmod{r^L}$.

Modulo $p^{a(i+1)}$ we have $m+h\equiv x_i\equiv p^{ai}r^i=k^i$, and modulo $r^{i+1}$ we have $m+h\equiv h\equiv k^i$. Hence $m+h\equiv k^i\pmod{k^{i+1}}$, the last nonzero digit of $m+h$ is $1$, and $f_k(m+h)=1$.

Modulo $p^{a(i+1)}$ we have $n+h\equiv x_j\equiv0$, because $j\ge i+1$, and again $n+h\equiv k^i\pmod{r^{i+1}}$. So $n+h=k^ic$ for an integer $c$ with $p^a\mid c$ and $c\equiv1\pmod r$. In particular $k\nmid c$, so the last nonzero digit of $n+h$ is $c\bmod k$. It is divisible by $p^a$, hence is not $1$, and $f_k(n+h)=0$.

But $u_s(m+h)=u_s(n+h)$ for all $s$, so $f_k(m+h)=f_k(n+h)$, a contradiction.

(iii) If $k$ is a power of a prime $\ell$, every $k$-automatic sequence is $\ell$-automatic \cite[Theorem~6.6.4]{as} and has the form \eqref{eq:coding} with $t=1$. If $k$ is not a prime power, apply (i) and (ii).\qed

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main} and Lemma~\ref{lem:suffix} are proved in Lean~4 with Mathlib, using only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The file \texttt{Challenge.lean} defines \texttt{IsAutomatic k u} as finiteness of the $k$-kernel, as above, and \texttt{IsPrimeCoding a} as the existence of distinct primes, automatic sequences over finite types and a map $\varphi$ satisfying \eqref{eq:coding}. The sets \texttt{automaticReals k b}, of the numbers that are $k$-automatic in base $b$, and \texttt{primeCodedReals b}, which is $\PC_b$, consist of the values of Mathlib's \texttt{Real.ofDigits d}, the sum $\sum_nd(n)b^{-n-1}$, over all digit sequences $d$ of the two kinds, and \texttt{lastDigitOne k hb} is $f_k$ with values in $\{0,\dots,b-1\}$. For integers $k$ and $b$ the three parts of Theorem~\ref{thm:main} are the following theorems.
\begin{verbatim}
lastDigitOne_automatic (hk : 2 ≤ k) (hb : 2 ≤ b) :
  IsAutomatic k (lastDigitOne k hb)
lastDigitOne_not_primeCoded (hk : 2 ≤ k) (hb : 2 ≤ b) (hpp : ¬ IsPrimePow k) :
  Real.ofDigits (lastDigitOne k hb) ∉ primeCodedReals b
automaticReals_subset_iff (hk : 2 ≤ k) (hb : 2 ≤ b) :
  automaticReals k b ⊆ primeCodedReals b ↔ IsPrimePow k
\end{verbatim}
Lemma~\ref{lem:suffix} is \texttt{suffix\_lemma}. The Lean proof of (ii) goes through a more general statement about the last nonzero digits of $n$, of which the argument above is the case needed here.

Theorem~\ref{thm:cdm} is cited and not formalized, so Connecting step~\ref{step:gca}, which applies it, is outside the Lean proof. The equivalence of finite kernels with finite automata is also cited. The Lean files and instructions for checking them are in the
\href{https://github.com/6/clank-lab/tree/automatic-numbers-v1/results/automatic-numbers}{public repository}.

\end{document}